\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sergeev’s knapsack correlation gap conjecture},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68W25, 90C27, 60C05, 68T05},
  pdfkeywords={fractional knapsack, correlation gap, adaptive testing, decision trees, explained variance}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{cells}{878}{%
  \ifstrequal{#1}{least}{1000129606140155770654534}{%
  \textbf{[MISSING VAL: #1]}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{cells}{eight hundred seventy-eight}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[Sergeev's knapsack correlation gap conjecture]{Sergeev's knapsack correlation gap conjecture}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\subjclass[2020]{68W25, 90C27, 60C05, 68T05}
\keywords{fractional knapsack, correlation gap, adaptive testing, decision trees, explained variance}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/sergeev-knapsack-correlation-gap-conjecture}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For a unit knapsack take \(0\le a_i,z_i\le1\) with \(\sum_i a_i z_i\le1\). Include items independently with probabilities \(z_i\). For nonnegative values \(v_i\), the expected best feasible value in the sample is at least \(c\sum_i v_i z_i\), where \(c=(1-e^{-2})/2\). Every \(b>c\) fails even for equal sizes and unit values. For strictly positive values this proves Sergeev's correlation gap conjecture. For sizes and independent bit means \(a_i,p_i\in(0,1]\) and \(x_i\in[0,1]\) with \(\sum_i a_i p_i x_i\le1\), one random tree tests each item with probability at least \(c x_i\). Tests must fit and charge only on success. Every \(b>c\) fails for testing even with a common size, a common mean and all \(x_i=1\). For additive functions of independent Bernoulli bits with biases in \((0,1)\), the infimum of the ratio of best explained variance with at most \(S\) splits to a positive entropy linear program optimum differs from \(c\) by \(O(\log\log S/\log S)\) as \(S\) grows. Companion page and archive: \url{https://mathdiscoveries.org/results/sergeev-knapsack-correlation-gap-conjecture}.
\end{abstract}

\maketitle

\section{What can one test before the knapsack fills?}

Take \(n\ge2\) independent offers of size \(a\in(1/2,1]\), each present
with probability \(1/(na)\). They fill the knapsack in expectation,
but at most one fits. As \(n\to\infty\) and then \(a\downarrow1/2\),
the expected count tends to two and the probability of any offer to
\(1-e^{-2}\). Sergeev conjectured that this example gives the worst
loss even among mixed sizes \cite{Sergeev}.

We attain the limiting factor while committing to every tested success.
For example, with sizes \(3/4,1/2,1/4\) and means \(1/2\), test the
largest first. On success test only the smallest, while on failure we can test both
others. The testing probabilities are \(1,1/2,1\). For general means
we randomize the first chain to protect access to each item.

\subsection{Testing, packing and prediction}
Set \(c=(1-e^{-2})/2\). Use real vectors indexed by \([n]=\{1,\dots,n\}\),
\(n\ge0\) integral, coordinatewise inequalities and the usual dot product
(empty sums vanish). Both testing models use independent bits \(X_i\)
of means \(p_i\). At each node, including the root, a deterministic
tree stops or tests an index unused on that path, branching on its bit.
A random tree is drawn independently of the bits. Probabilities average
over both choices. Ties in maxima are immaterial.

\begin{theorem}[Knapsack testing]\label{thm:1}
 For all \(a,p\in(0,1]^n\) and \(x\in[0,1]^n\)
with \(\sum_i a_i p_i x_i\le1\), start every path with capacity one.
A test of \(i\) requires remaining capacity at least \(a_i\) before the
outcome is known and consumes \(a_iX_i\). Impose this on every path
and no further bound on the number of nodes. There exists one distribution
on these trees with
\(\Pr(i\text{ tested})\ge c x_i,\ (i\in[n])\).
\end{theorem}

\begin{theorem}[Sharpness for tests]\label{thm:testsharp}
For every \(b>c\) there exist \(n\ge1\), a common size \(s\) and a common probability \(q\), both in \((0,1]\),
with \(nsq\le1\) such that for \(a_i=s,\ p_i=q,\ x_i=1\)
every distribution on knapsack trees tests some item with
probability strictly less than \(b\).
\end{theorem}

\begin{theorem}[Offline knapsack]\label{thm:2}
 For all \(a\in[0,1]^n\), \(v\in[0,\infty)^n\)
and \(z\in P(a)=\{u\in[0,1]^n:a\cdot u\le1\}\), let \(R\subseteq[n]\)
include items independently with probabilities \(z_i\). Put
\[
 V(R)=\max\left\{\sum_{i\in B}v_i:B\subseteq R,\ 
                         \sum_{i\in B}a_i\le1\right\}.
\]
The empty set is allowed, also when \(R=\varnothing\). Define
\(\mathrm{CG}(a,v,z)=\mathbb E V(R)/(v\cdot z)\) for \(v\cdot z>0\)
and one otherwise. Then
\(\mathbb E V(R)\ge c\,v\cdot z\).
\end{theorem}

\begin{theorem}[Sharpness offline]\label{thm:offsharp}
For each \(b>c\) there exist \(n\ge1\) and \(s,q\in(0,1]\)
with \(nsq\le1\) such that for \(a_i=s,\ z_i=q,\ v_i=1\)
we have \(\mathbb E V(R)<bnq\) and \(\mathrm{CG}(a,v,z)<b\).
\end{theorem}

\begin{corollary}[Sergeev's conjecture]\label{cor:sergeev}
For all \(a\in[0,1]^n\), strictly positive \(v\) and every
\(z\in P(a)\), we have \(\mathrm{CG}(a,v,z)\ge c\).
\end{corollary}
Indeed, divide the offline bound by \(v\cdot z\) when it is positive.
At the origin the ratio convention gives one.

\begin{theorem}[Split budget]\label{thm:3}
 Let \(S\ge1\) be an integer and \(p\in(0,1)^n\).
An \(S\)-split tree has at most \(S\) internal nodes in the entire
tree and no capacity constraint. Write \(L=\log_2(S+1)\) and
\(h(t)=-t\log_2 t-(1-t)\log_2(1-t)\) for \(0<t<1\).
For every \(w\in\mathbb R^n\), let \(f=\sum_i w_iX_i\). Leaves predict
conditional means. For a deterministic tree \(T\) with reached leaf
\(J_T\), its explained variance is
\(\mathcal E(T)=\operatorname{Var}(f)-\mathbb E[\operatorname{Var}(f\mid J_T)]\).
The entropy linear program has feasible set and optimum
\[
 \begin{aligned}\mathcal P_S(p)&=\{x\in[0,1]^n:\ \sum_i x_i\le S,\ 
                       \sum_i h(p_i)x_i\le L\},\\
 P^*_S(p,w)&=\max_{x\in\mathcal P_S(p)}
                     \sum_i w_i^2p_i(1-p_i)x_i.\end{aligned}
\]
Let \(c_S\) be the infimum over such \(n,p,w\) with \(n\ge1\) and positive
optimum of \(\max_T\mathcal E(T)/P^*_S(p,w)\), maximizing over
deterministic \(S\)-split trees.

There is an absolute integer \(S_0\ge1\) such that for every \(S\ge S_0\),
every \(n\ge0\), every \(p\in(0,1)^n\) and every \(x\in\mathcal P_S(p)\), one distribution
on \(S\)-split trees satisfies simultaneously
\[
 \Pr(i\text{ tested})\ge
 x_i\left(1-\frac{32\log_2 L}{L}\right)\left(c-\frac2{L^2}\right)
 \ge x_i\left(c-\frac{16\log_2 L}{L}\right)\qquad(i\in[n]).
\]
\end{theorem}

\begin{theorem}[Rate]\label{thm:rate}
There are an absolute integer \(S_0\ge2\) and an absolute real
\(C>0\) such that every integer \(S\ge S_0\) satisfies
\(|c_S-c|\le C(\log_2\log_2 S)/\log_2 S\).
\end{theorem}

\begin{theorem}[Joint guarantee]\label{thm:joint}
For \(n\ge1\) the testing bound of Theorem~\ref{thm:1}, the offline
bound of Theorem~\ref{thm:2} and Corollary~\ref{cor:sergeev} hold under
their respective hypotheses. For each \(b>c\) one can choose the
\(n,s,q\) of Theorem~\ref{thm:testsharp} so that also
\(\mathbb E V(R)<bnq\) for \(a_i=s,\ z_i=q,\ v_i=1\).
There are absolute constants \(S_0\ge2\) (an integer) and \(C>0\) such that
for every integer \(S\ge S_0\) both split bounds of Theorem~\ref{thm:3}
hold for \(n\ge1\) and the estimate of Theorem~\ref{thm:rate} holds with \(C\).
\end{theorem}
Take the larger of the two thresholds and use the common sharpness example below.
For the separate results at \(n=0\), the root leaf suffices and both sides of the offline inequality vanish.

\subsection{What the finite sums measure}
Write \(P_p(y)\) for the product of
\(p_i\) over ones in \(y\) and \(1-p_i\) over zeros. Write \(E_p\)
for summation against these weights. In the next two identities a
tree may be any finite binary query tree, even one repeating an index.
On any probability space take independent measurable bits of means \(p_i\).

\begin{proposition}[Testing probability]\label{prop:prob}
Since \(p_i=\Pr(X_i=1)\), \(p\in[0,1]^n\). Let the random tree have mass function \(\mu\)
with measurable point events and be independent of the bit vector.
For each \(i\) the probability of testing it is
\(\sum_T\mu(T)E_p[\mathbf1\{T\text{ tests }i\}]\).
\end{proposition}
Indeed, the trees are countable. Each joint atom \((T,y)\) has
mass \(\mu(T)P_p(y)\), so summing the event gives the identity.

\begin{proposition}[Prediction error]\label{prop:variance}
For \(p\in(0,1)^n\), real \(w\) and fixed \(T\), put \(m_T(y)\)
equal to the \(P_p\)-weighted sum of \(f\) on the leaf of \(y\)
divided by that leaf's mass. Then
\[
 E_p[(f-E_p f)^2]-E_p[(f-m_T)^2]
 =\operatorname{Var}(f)-\mathbb E[\operatorname{Var}(f\mid J_T)].
\]
\end{proposition}
Each input \(y\) has positive mass, so its leaf has positive mass even
if repeated tests leave other leaves unreachable. Group by the atoms of the
sigma-algebra generated by the leaf. The mean on each atom is
\(m_T\) and the mean squared residual there is its conditional variance.

\begin{proposition}[Attainment]\label{prop:max}
The subset maximum exists for every \(R\) and all real \(a,v\).
For all real \(p,w\) and integers \(S\ge0\), the maximum of the
finite prediction expression on \(S\)-split trees and the linear
program maximum exist. Outside the probability model use the same
algebraic sums, set division by zero to zero and use
\(\log_2|t|\) for nonzero log arguments \(t\), with log zero set to
zero.
For \(S\ge1\) the original set of ratios defining \(c_S\)
is nonempty and has greatest lower bound \(c_S\).
\end{proposition}
The subset and tree families are finite and contain the empty choice
and the root leaf respectively. The polytope is compact and contains
zero. A fair bit of unit weight gives a positive optimum for \(S\ge1\),
and the root leaf guarantees every eligible ratio is nonnegative.

At \(S=0\), the constraints \(x_i\ge0\) and \(\sum_i x_i\le0\) force
\(x=0\). Thus the optimum is zero and the ratio set is empty.

\subsection{Where the loss occurs}

Sergeev \cite{Sergeev} treats single classes \((1/(k+1),1/k]\)
for integers \(k\ge1\) and proves \(4/9\) for sizes at most \(1/2\).
Randomly choosing a class would dilute its marginals. Instead a chain
protects large items and a second block after success or a clock ring
helps small ones.

In contention resolution \cite{CVZ}, fractional load one allows total
inclusion probability above one on items larger than half, impossible
in the packing hull of Goemans and Pan \cite{GP}. Equal reciprocal
sizes give a uniform matroid \cite{LS}. We choose the order freely,
unlike random order with bounded sizes \cite{AW}, forward or reverse
order \cite{MMS} or two-level online selection \cite{BMMP}.
Jiang, Ma and Zhang \cite{JMZ} use the one-success obstruction online
at unit density. We claim neither online selection nor monotonicity.

The comparison with Yoshinaga and Kawase \cite{YK} is from the abstract
only, which treats online random sizes under hard and soft capacity constraints.
The abstract of Feldman and coauthors \cite{FKLS}, our only source for
that comparison, concerns changes to the selection as the active set
changes. Assortment choice under consecutive stays \cite{ZLH} has a
different resource constraint. The probing and stochastic knapsack
literature \cite{GN,DGV,BT} compares expected total rewards. In particular
the usual stochastic knapsack can attempt an item with less space left
than its maximum size. Here every test must fit even on success.
Other comparisons concern submodular rewards \cite{HKL} or the cost
of deciding a threshold \cite{DHK}.

Our blocks use the truncated-success principle also found in the
weighted bounds of Barman and coauthors \cite{BFGG}. We give the
short argument for our two truncations. For the split bound we use
the leaf entropy identity \cite{Boecherer,ABB}. The amortized information
comparison in \cite{ABB} fixes a function and input law. We need a
threshold independent even of the least likely bit outcome. Tunstall
coding also grows trees with a leaf budget. The abstracts of
\cite{DRSS,Baer}, on which we base this comparison, concern parsing
and dictionary construction. Here the next index may depend on the path.

In unpublished work, \emph{Constant-factor size-limited decision trees for additive
Bernoulli models via an entropy-budget linear program}, the author obtained
\(c_S\to c\) and \(c_S\ge(1-e^{-2})/(3-e^{-2})\) for \(S\ge1\).
We use neither result. Our upper bound adapts the equal-bias example from that work.
This does not establish optimality of the rate or a bound for a particular greedy rule.

\section{Proof strategy}

First, we allow extra cost for small items in a block. Second, we charge for information
revealed by tests to count paths reaching a given information level.

Write \([t]_+=\max(t,0)\). For \(t\ge0\) define
\[
 k(t)=\int_0^1 e^{-tv}\,dv,\qquad
 \mu(t)=\int_0^1(1+tv)e^{-tv}\,dv=2k(t)-e^{-t},\qquad
 c=k(2)=(1-e^{-2})/2 .
\]
Both integrands decrease weakly in \(t\) from one. For \(t>0\), \(k(t)=(1-e^{-t})/t\).
We use natural logs \(\ln\), measure information in bits and take all implied constants absolute.

\section{Three tools for constructing blocks}

\subsection{Hidden data}\label{part:1}
Consider a finite procedure with independent private randomness,
examining each item at most once. Item data are independent across
items and hidden until examination. Fixing everything except the
data of \(i\) fixes whether \(i\) is examined. Thus examination
is independent of those data, including any independent hidden
enablement bit \(E_i\) of mean \(e_i\). To examine \(E_iX_i\),
return zero when disabled and otherwise test \(X_i\). The test
probability is \(e_i\) times the examination probability.

Pre-sample all private choices, including enablements and coins for
each history. Contract disabled calls to their prescribed continuations.
Enabled calls use only actual tests and the seed. Each seed thus gives
one of finitely many deterministic trees of depth at most \(n\).
Time comparisons are measurable. Ignore infinite times, break finite
ties by event type then index, and stop on null histories if necessary.

\subsection{One or two successes}\label{part:2}
On a finite set \(J\) let independent
bits \(Y_i\) have means \(p_i>0\) with \(\sum_J p_i\le\lambda\).
There is a random ordered subset, chosen independently of the bits,
which when examined until exhaustion or the \(j\)-th success gives
every item examination probability exactly \(k(\lambda)\) for \(j=1\)
or exactly \(\mu(\lambda)\) for \(j=2\).

Let \(z_i\) be the probability of examining \(i\) and seeing a success.
Counting these successes gives
\[
 z_i\ge0,\qquad \sum_{i\in I}z_i\le
 f(I)=\mathbb E\min\bigl(j,\sum_{i\in I}Y_i\bigr)
 \quad(I\subseteq J).
\]
Conversely, discard nonpositive objective coefficients and order the
rest by decreasing coefficient, breaking ties by index. Each prefix
attains its truncated count on every realization. Weighting its tight
inequality by the coefficient drop to the next item (finally to zero)
and summing proves optimality over the displayed region. Thus the
region lies in the convex hull of order vectors. Otherwise for an
outside \(z\) take the nearest hull point \(v\) by compactness.
Differentiating squared distance along segments to hull points \(u\)
gives \((z-v)\cdot(u-v)\le0\), contradicting optimality for \(z-v\).

For \(\phi(h)=\min(j,h)\), splitting a bit of mean \(b+b'\le1\)
into independent bits of means \(b,b'\) changes the conditional
expectation given the other count \(h\) by
\(bb'(\phi(h+2)-2\phi(h+1)+\phi(h))\le0\).
Split every bit of \(I\) into \(M>1\) equal parts by repeated splitting.
For \(t=\sum_I p_i\), the zero-count probability
\(\prod_I(1-p_i/M)^M\) tends to \(e^{-t}\), using
\(\ln(1-u)=-u+O(u^2)\) near zero. The one-count probability is
the zero-count probability times \(\sum_I p_i/(1-p_i/M)\), hence
tends to \(te^{-t}\). This includes original probabilities one.
The original truncated expectations are therefore at least
\(1-e^{-t}=tk(t)\) or \(2-(2+t)e^{-t}=t\mu(t)\).
Monotonicity gives all inequalities for \(z_i=p_i k(\lambda)\)
or \(p_i\mu(\lambda)\), respectively. Divide by \(p_i\) using
Section~\ref{part:1}. The empty order handles an empty set.

\subsection{Unequal loads}\label{part:3}
Each of a finite set of independent costs
lies in \([0,a_i]\), has mean at most \(d_i>0\), and is revealed
at examination. Suppose \(\sum_i d_i\le s\). For \(r,a\ge0\) set
\[
 G(s,r,a)=
 \begin{cases}
 \displaystyle\int_0^1\left[1-\frac{1-e^{-st/r}}{1-a/r}\right]_+dt
       & a<r,\\
 0 & a\ge r .
 \end{cases}                                                     \tag{1}
\]
In capacity \(r\) starting empty, one feasible procedure examines each
\(i\) with probability at least \(G(s,r,a_i)\).

A second version starts with independent initial consumption in \([0,r]\)
of mean at most \(U\). For \(0<R\le r\) and all \(a_i\le r-R\),
one procedure examines only at consumption at most \(R\), giving
every probability at least \([1-U/R]_+ k(s/R)\). If \(U\le R\)
the final expected consumption is at most \(R-(R-U)e^{-s/R}\).

For the first version stop if \(r=0\), otherwise put \(R=r\).
For the second stop if \(U\ge R\), which also works at equality.
Take fresh independent priorities with densities
\(f_i(t)=e^{-d_i t/R}/k(d_i/R),\  0\le t\le1 \).
In increasing priority order, place adjacent intervals of lengths \(d_i\)
starting at zero. For item \(i\) with interval starting at \(b\) put
\(Q_i=e^{-b/R}k(d_i/R) =\frac1{d_i}\int_b^{b+d_i}e^{-u/R}\,du\).
Fix the order. At the turn of \(i\) require enough capacity for \(a_i\)
in the first version and consumption at most \(R\) in the second.
Let \(P_i\) be the probability of meeting this requirement for the given
order, averaging over the initial state, previous costs and coins. This
number is determined recursively from laws. When allowed, examine with
fresh probability \(\min(1,\alpha Q_i/P_i)\), skipping if \(P_i=0\),
where \(\alpha=1\) or \(1-U/R\) respectively. Thus the examination
probability given the order is \(\min(P_i,\alpha Q_i)\), and its
expected cost contribution is at most \(\alpha d_i Q_i\) by Section~\ref{part:1}.
Summing up to \(b\) bounds added mean consumption by
\(\alpha R(1-e^{-b/R})\).

In the first version for \(a_i<R\) failure to fit requires consumption
above \(R-a_i\). Markov's inequality gives
\(P_i\ge\Phi_i(e^{-b/R})\), where
\(\Phi_i(x)=[(x-a_i/R)/(1-a_i/R)]_+\).
As \(0\le\Phi_i(x)\le x\) on \([0,1]\), the examination probability
is at least \(k(d_i/R)\Phi_i(e^{-b/R})\). Larger sizes have bound zero.

To average over orders, condition on the priority of \(i\) being \(t\).
Each other item \(j\) precedes it independently with probability
\((1-e^{-d_jt/R})/(1-e^{-d_j/R})\), by integrating its density.
Thus each factor in the conditional expectation of \(e^{-b/R}\)
is \(1-(1-e^{-d_j/R})\Pr(T_j<t)=e^{-d_jt/R}\).
Writing \(D_*=\sum_j d_j\), the product is \(e^{-(D_*-d_i)t/R}\).
The conditional mean of the maximum of two affine functions dominates
their maximum at the mean. Applying this to \(\Phi_i\) and integrating
against \(f_i\) cancels the normalizing factor, giving at least
\[
 \int_0^1\left[\frac{e^{-D_*t/R}-(a_i/R)e^{-d_it/R}}{1-a_i/R}\right]_+dt
 \ \ge\ G(s,R,a_i).
\]
The last inequality uses \(D_*\le s\) and \(e^{-d_it/R}\le1\).

In the second version the mean at \(b\) is at most
\(U+\alpha R(1-e^{-b/R})=R-(R-U)e^{-b/R}\), also giving the
final bound at \(D_*\le s\). Markov's inequality gives
\(P_i\ge\alpha e^{-b/R}\ge\alpha Q_i\).
The same priority product now gives mean examination probability
\(\alpha\int_0^1 e^{-D_*t/R}dt\ge\alpha k(s/R)\).
The threshold ensures room on every examination. This proves both versions.

\section{The two blocks}

For now let each item have a success bit of mean \(0<p_i\le1\),
size \(0<a_i\le1\), and a nominal load \(d_i\ge a_i p_i\), with
\(\sum_i d_i\le1\). Call sizes in \((0,1/3]\) tiny, \((1/3,1/2]\)
medium and \((1/2,1]\) big. Tiny and medium items together are small.
Let \(s,m\) be the total nominal loads of the tiny and medium items
respectively. The initial chain charges the size on success and zero
on failure. A block uses only unexamined small items, charging medium
items in the same way. For tiny items in blocks we allow any cost in
\([0,a_i]\) of mean at most \(d_i\), possibly dependent on their own bit.
All pairs of bits and costs are independent across items. The aim is
to examine every item with probability at least \(c\).

Choose a policy \((\ell,v,y,w)\in[0,1]^4\) from \(s,m\) alone.
Use the abbreviations
\[
 z=e^{-3m},\quad K=k(3m),\quad d=3m\mu(3m)=2-(2+3m)e^{-3m},
 \qquad U=\tfrac23(1-e^{-3s/2}).
\]

\subsection{The block guarantee}\label{part:4}
For any given available subset with its original product
law there are two feasible blocks, one for residual capacity \(r\in[0,1]\)
and one for full capacity. For each available item of size \(a\) they
simultaneously give the following lower bounds on examination probabilities.
\[
\begin{array}{c|cc}
 &R(r)\text{ in residual capacity}&A\text{ in full capacity}\\ \hline
 \text{medium}&\ell K\,{\bf1}_{a\le r}
        &(1-v)[1-2U]_+k(2m)+v\mu(3m)\\
 \text{tiny}&(1-\ell(1-z))G(s,r,a)
        &(1-v)k(3s/2)+vV
\end{array}                                                       \tag{2}
\]
Here \(g=G(s,1,a),\ h=G(s,1/2,a)\) and
\(V=g(1-d/2)-[g/2-h]_+\min(d,2-d)\).

Available medium means sum to at most \(3m\) since \(p_i\le d_i/a_i\).
In residual capacity, with probability \(\ell\) run Section~\ref{part:2}
for one success on fitting medium items with \(\lambda=3m\). Conditional
on this choice, success has probability at most \(3mK=1-z\) by the
exact marginals. Stop on success. Otherwise, including omission of the
phase, use Section~\ref{part:3} for tiny items in capacity \(r\).
Their laws are unchanged. Use an empty block at zero capacity.

In full capacity with probability \(1-v\) use the threshold procedure
of Section~\ref{part:3} twice. Start empty with tiny items at \(R=2/3\),
ending with mean consumption at most \(U\). Use this consumption law
to compute the coins for medium items at \(R=1/2\), with independent
costs and fresh priorities.

With probability \(v\) run Section~\ref{part:2} for two medium successes
at \(\lambda=3m\). At least half remains before the second success.
The success count \(N\in\{0,1,2\}\) has mean at most \(d\). Give tiny
items capacity \(1-N/2\) in Section~\ref{part:3}, discarding any surplus.
The bounds are \(g,h,0\) with \(g\ge h\ge0\), since increasing \(r>a\)
in (1) decreases the numerator and increases the denominator of the
subtracted fraction.

Every block law gives a mean and averaged bound in the convex hull of
\((0,g),(1,h),(2,0)\). Minimizing over all laws on \(\{0,1,2\}\) of
mean \(t\), including those unavailable to the block, gives the lower hull.
It is \(g(1-t/2)\) for \(h\ge g/2\) and follows both segments through
\((1,h)\) otherwise. Both are nonincreasing, giving \(V\) at \(d\)
as a lower bound in (2).

\section{Exits from the initial chain}

Set \(b_i=1\) for big items, \(2a_i y\) for tiny items and \(2a_i w\)
for medium items. Then \(0\le b_i\le\min(1,2a_i)\).
Write \(u_i=p_i b_i\). Independently for each item sample a private
time \(T_i\) with
\[
        \Pr(T_i\le t)=(1-e^{-u_i t})/p_i\qquad(0\le t\le1),       \tag{3}
\]
putting the remaining probability at infinity. This is valid since
the right side is nondecreasing and at most \(b_i t\).
For each item add two independent exponential clocks of rates
\[
 \lambda_i^{\rm pad}=b_i(d_i/a_i-p_i),\qquad
 \lambda_i^{\rm full}=(2-b_i/a_i)d_i .                            \tag{4}
\]
Add one more full clock of rate \(2(1-\sum_i d_i)\). All rates are
nonnegative. A clock of rate \(\lambda\) survives to \(t\) with
probability \(e^{-\lambda t}\), and rate zero means infinity.
All times and clocks are mutually independent and independent of the
item data.

Examine items in increasing finite time until the first success,
the first clock ring, or time one. A success of \(j\) leads to the
residual block at \(1-a_j\). A padding ring for \(j\) reserves \(a_j\)
and leads to exactly the same residual capacity, \textbf{without examining}
or excluding \(j\) if still unexamined. All clocks remain active after
failures, including those attached to failed items. A full ring or
reaching time one without exit leads to the full block. Only unexamined
items are available. Every initial examination starts with capacity
one, so the procedure is feasible on every path.

\subsection{Exit and availability}\label{part:5}
Up to time one the no-exit
probability is \(e^{-2t}\). Direct examination on the chain has
probability \(b_i c\). Given an exit cause and time \(t\), excluding
the successful item if the cause is a success, the indicators of
remaining unexamined are independent with respective probabilities
\(D_i(t)=1-\frac{1-p_i}{p_i}(e^{u_i t}-1)\).
The same law holds at the terminal atom \(t=1\) with no prior exit.
Given the unexamined set as well, its data have the original product law.

Indeed, sample the input in advance for analysis. The potential success
time is \(T_i\) for a successful bit and infinity otherwise. Its survival
is \(1-p_i\Pr(T_i\le t)=e^{-u_i t}\). These times are independent
of each other and of all clocks. The three rates per item sum to
\(2d_i\), and the total including the extra clock is two. Hence a
cause of rate \(\lambda\) has exit density \(\lambda e^{-2t}\),
with remaining mass \(e^{-2}\) at the deadline. For direct examination
of \(i\), its own time has density \(b_i e^{-u_i t}\) and every other
cause, including both of its private clocks, must survive. Their joint
survival is \(e^{-(2-u_i)t}\). Integration gives \(b_i c\).

In the exit density, restricting any other item's data or time replaces
its survival factor by the probability of survival with that restriction.
The product therefore gives independent conditional laws for almost
every exit time and likewise at the deadline. A clock conditions even
its own item only on survival of its potential success. Under survival,
\(T_i>t\) has probability \((1-\Pr(T_i\le t))e^{u_i t}=D_i(t)\),
equal to one if \(p_i=1\). On \(T_i>t\) survival is automatic, so
unexamined data retain their laws. Blocks use fresh randomness.

\subsection{A focal small item}\label{part:6}
Fix one small item of size \(a\)
and write \(b=b_i,\ p=p_i,\ u=pb\). Use its row of (2) and put
\[
\begin{aligned}
 B&=R(1/2),\\
 W&=\inf_{0\le r\le1/2}
       \left\{\left(2-\frac1{1-r}\right)A+\frac{R(r)}{1-r}\right\},\\
 H&=2\{s(1-y)+m(1-w)\}A+2(sy+mw)B+(1-s-m)W,\\
 \rho&=e^{-2}/c,\qquad \gamma=(1-\rho)/2,\qquad
 \delta=(1/2-\rho)/2 .
\end{aligned}                                                     \tag{5}
\]
The examination probability divided by \(c\) is at least
\[
 F=b+(H-uB)\{1-\gamma b+u(\gamma-\delta b)\}
               +\rho A\{1-b+u(1-b/2)\}.                          \tag{6}
\]
For a lower bound uniform in the focal mean it suffices to check
\(u=0\) and \(u=u_*\), with \(u_*=2y\min(a,s)\) for tiny items
and \(u_*=2w\min(a,m)\) for medium items.

To see this, consider exit rates weighted by the appropriate block
bound conditional on the focal item being available. Small-item
successes and padding together have rate \(2(sy+mw)\), always
leaving at least \(1/2\). As \(R\) is nondecreasing, each gets at
least \(B\). Small-item full clocks have rate
\(2\{s(1-y)+m(1-w)\}\). A big item of size \(1-r\) has combined
success and padding rate \(d_j/(1-r)\) and full rate
\(d_j(2-1/(1-r))\), giving at least \(d_j W\).
At \(r=0\) the expression for \(W\) is \(A\), so the extra full
clock supplies at least \(W\) per unused unit of load.

The focal success itself precludes further examination. Remove only
its rate \(u\) from the coefficient of \(B\). Its padding and full
clocks still allow availability with probability \(D_i(t)\).
Because \(a p\le d_i\) and \(p\le1\), we have
\(0\le u\le u_*\le 2(sy+mw)\). In particular \(H-uB\ge0\).
Examination of \(i\) occurs on the chain, in a block after an early exit or in the deadline block, at most once.
Summing their lower bounds from Sections~\ref{part:4} and~\ref{part:5} gives
\[
 \Pr(i\text{ examined})\ge bc+(H-uB)\int_0^1 e^{-2t}D_i(t)\,dt+e^{-2}A D_i(1).
\]
For \(x=bt\in[0,1]\) expand the exponential in \(D_i\) and regroup
the absolutely convergent series to get
\[
 D_i(t)=1-x+\sum_{j=1}^\infty p^j\frac{x^j}{j!}
                           \left(1-\frac{x}{j+1}\right)
 \ge 1-bt+u(t-bt^2/2).
\]
Every discarded term is nonnegative, also for \(p=1\).
Against the probability density \(e^{-2t}/c\) on \([0,1]\),
integration by parts gives moments of \(t,t^2/2\) equal to
\((1-\rho)/2\) and \((\gamma-\rho/2)/2=\delta\).
This proves (6). The moments imply \(0<\delta<\gamma<1\).
The quadratic coefficient of \(u\) is \(-B(\gamma-\delta b)\le0\),
so \(F\) lies above its endpoint chord, including the trivial
one-point case \(u_*=0\).

\section{One policy for each pair of loads}

\subsection{Bounds over intervals}\label{part:7}
With policy and class fixed,
\(A,B,R(r),W\) are nonnegative and nonincreasing separately in
\(s,m,a\), even when their formulas are evaluated on the entire
square \(0\le s,m\le1\). For the medium formula on \([1/3,1/2]\),
\[
                     W=\min\{(1-2a)A/(1-a),2B\}.                \tag{7}
\]
For the tiny formula on \([0,1/3]\) take any partition of
\([a,1/2]\). A lower bound for \(W\) is the minimum of
\((1-2a)A/(1-a)\) and, for each consecutive pair \(r_0<r_1\),
\[
                 \frac{1-2r_1}{1-r_1}A+\frac{R(r_0)}{1-r_0}.     \tag{8}
\]

Indeed, (1) decreases weakly with \(s,a\), including its zero branch.
The envelope in Section~\ref{part:4} increases weakly in the two input heights
by its minimization description and decreases weakly in its mean.
Here \(d\) increases with \(m\) since the derivative of
\(2-(2+t)e^{-t}\) is \((1+t)e^{-t}\). Also \(U\) increases with
\(s\) and \(z\) decreases with \(m\). These facts and monotonicity of
\(k,\mu\) prove the assertions for (2). The infimum in (5) has
nonnegative coefficients, preserving these monotonicities.

Below \(a\), the residual term vanishes and the coefficient of \(A\)
decreases to \((1-2a)/(1-a)\). For medium sizes above or at \(a\),
the expression is affine in \(1/(1-r)\) and has endpoint values
at least \((1-2a)A/(1-a)\) at \(a\) and exactly \(2B\) at \(1/2\).
The limit from below proves (7), including \(a=1/2\). For tiny sizes
\(R(a)=0\), also at \(a=0\). On each partition interval the first
term decreases and the second increases weakly. Taking opposite
endpoints gives (8).

\subsection{Medium sizes at low loads}\label{part:8}
If \(s+m\le1/8\), policy
\((1,1,1,1)\) gives \(F\ge1\) on the entire medium interval.

We use \(\rho>312/1000,\ \gamma<344/1000,\ \mu(3/8)>97/100\),
verified below by integer bounds. Write \(\varepsilon=1/2-a\),
so \(0\le\varepsilon\le1/6\), \(b=1-2\varepsilon\) and
\(A=\mu(3m)>97/100\). Now
\[
 3\varepsilon\le\frac{4\varepsilon}{1+2\varepsilon}\le1/2,\qquad
 B=k(3m)\ge1-3m/2\ge13/16
\]
using \(e^{-t}\ge1-t\). Thus \(W\ge3\varepsilon A\) by (7)
and \(A\le1\). As \(u\le2m\), \(H-uB\ge(7/8)W\). Dropping
nonnegative terms in (6) yields
\[
 F\ge1-2\varepsilon+\varepsilon A
       \left\{\tfrac{21}{8}(1-\gamma)+2\rho\right\}\ge1
\]
since \((97/100)((21/8)(656/1000)+624/1000)>2\).
This includes \(\varepsilon=0\) without needing slack there.

\subsection{Finite cover}\label{part:9}
For every \(s,m\ge0,\ s+m\le1\) there
is a single policy giving \(F\ge1\) for both small classes at all their
sizes and for the full range \(0\le u\le u_*\).

The integer certificate in \texttt{compute.py} uses the following
policies, with each column scaled by 16.
\[
\begin{array}{c|rrrrrrrrr}
\text{digit}&0&1&2&3&4&5&6&7&8\\ \hline
\ell &16&8&8&0&10&16&14&12&4\\
v    &16&4&6&4&7&5&6&5&8\\
y    &16&16&0&0&14&8&10&16&0\\
w    &16&16&4&16&6&2&2&12&0
\end{array}
\]

\textbf{Cover.} Start at denominator \(n=16\) (local notation).
Clip each closed grid square with lower corner \((i/n,j/n)\) and
side \(1/n\), \(i,j\ge0,\ i+j<n\), to \(s+m\le1\).
Read TREE in lexicographic order of \((i,j)\). A digit selects a policy.
A dot recursively visits children of denominator \(2n\) at indices
\((2i+e,2j+f)\) in lexicographic order of \((e,f)\in\{0,1\}^2\),
skipping index sums at least \(2n\). At each level the finite union
of closed cells covers the interior off grid lines and hence its
closure, including the hypotenuse. Use the first terminal cell in a tie.
Keep all four vertices if \(i+j+2\le n\), otherwise omit the upper right.

\textbf{Cell bounds.} Divide each of \([0,1/3]\), \([1/3,1/2]\)
into 80 equal closed intervals \([a_-,a_+]\), extending each class
formula to its left endpoint. Section~\ref{part:7} gives lower bounds
\(A_0,B_0,W_0\) at \(((i+1)/n,(j+1)/n,a_+)\) even outside the
triangle. For tiny items use (8) on 80 equal intervals from \(a_+\)
to \(1/2\) and include the separate bound up to \(a_+\).

Bound \(b\) by its endpoint values \(b_\pm\). For the two cases
of Section~\ref{part:6} use \(u_\pm=0\) or evaluate the nondecreasing
\(u_*\) at opposite corners for \(u_-,u_+\). Throughout the actual
cell, \(H-uB\) has nonnegative coefficients of \(A,B,W\), including
\(2(sy+mw)-u\) for \(B\). Substitute their lower bounds together.
The resulting \(H\) is affine in \(s,m\), so a lower bound \(H_0\)
at all vertices holds throughout by convex combination. Thus
\[
                      H-uB\ge[H_0-u_+B_0]_+.                     \tag{9}
\]
The \(B_0\) inside \(H_0\) and the subtracted \(B_0\) must be the
same. Taking the positive part uses \(H-uB\ge0\).
Both multipliers in braces in (6) are nonnegative, decrease with
\(b\), and increase with \(u\) on \([0,1]^2\), by the moment bounds
in Section~\ref{part:6}. Consequently we may use
\[
 b_-+[H_0-u_+B_0]_+\{1-\gamma b_++u_-(\gamma-\delta b_+)\}
      +\rho A_0\{1-b_++u_-(1-b_+/2)\}.                           \tag{10}
\]
This bounds each of the two endpoints. Concavity handles their
interior. No monotonicity of the complete expression \(F\) is assumed.

\textbf{Arithmetic.} Use scale \(Q=10^{24}\), mathematical floors
even on signed inputs, and \(\lceil p/q\rceil=-\lfloor-p/q\rfloor\)
for \(q>0\). Loads have denominator 256 and sizes and capacities
19200, with size increments 80 and 40 respectively for tiny and medium.
For tiny upper numerator \(a'\), 80 divides \(9600-a'\).

For the exponential routine take \(0\le x\le6\), \(t=x/64\).
For \(j\ge1\) write
\(E_j=1-t/j+t^2/(j(j+1))-\cdots=1-(t/j)E_{j+1}\).
Decreasing alternating terms give \(0\le E_{17}\le1\). For
\(j=16,\ldots,1\) subtract the ceiling of the upper product for
the lower bound and the floor of the lower product for the upper
bound. Six outward squarings of the resulting nonnegative interval
for \(E_1=e^{-t}\) enclose \(e^{-x}\). Substitute monotonically in
\(\rho=2e^{-2}/(1-e^{-2})\), reversing endpoints for \(\gamma,\delta\).
Section~\ref{part:8} also uses \(\mu(3/8)=(16-19e^{-3/8})/3\).

For (1) only \(s>0,\ a>0\) are needed at upper grid corners.
For \(r\le a\) use zero. For \(r>a\) the unclipped integrand is
\((r e^{-st/r}-a)/(r-a)\), positive until \(st/r=\ln(r/a)\).
For any \(0\le Z\le s/r\), integrate this unclipped expression up
to \(t=rZ/s\) and discard the rest. Together with nonnegativity this gives
\[
 G(s,r,a)\ge
 \left[\frac{r\{r(1-e^{-Z})-aZ\}}{s(r-a)}\right]_+.              \tag{11}
\]
The optimal cutoff is \(Z=\min(s/r,\ln(r/a))\).
To choose a rational cutoff, repeatedly extract factors of two
from \(r/a\), adding a lower bound for \(\ln2\) each time. For the
remaining ratio \(1\le v\le2\), and for 2 itself, use the first
32 terms of
\(\ln v=2\sum_{k=1,3,5,\ldots}\frac{((v-1)/(v+1))^k}{k}\).
This follows by integrating the geometric series for \(2/(1-z^2)\)
from zero to \((v-1)/(v+1)\le1/3\). The powers are exact rational
powers and the positive terms are rounded down individually. Take the
lesser of this accumulated lower logarithm and \(s/r\) rounded down.
Then \(0\le Z\le\ln240<6\) since \(r\le1,\ a\ge1/240\) and the
series for \(e^6\) through degree six exceeds 240. The argument
range is checked on every exponential call. Use the upper exponential
endpoint in (11) and floor the signed quotient before clipping.

\textbf{Rounding.} At positive \(t\) use the upper exponential endpoint in
  \(k(t)=(1-e^{-t})/t\). Use both endpoints for
  \(d=2-(2+3m)e^{-3m}\), reversing them under subtraction.
  Divide the lower \(d\) by \(3m>0\) for a lower \(\mu(3m)\).
  Use lower exponentials for \(z\) and
  \([1-2U]_+=[(4e^{-3s/2}-1)/3]_+\).

For \(V\), use the upper \(d\) with the lower \(g,h\) by the
  envelope monotonicities. The code checks \(0\le d\le2\) for
  these endpoints and \(g\ge h\ge0\) for the lower heights.
  Evaluate the whole envelope numerator before flooring. Floor
  the mixtures and residual products. In (8) compute the first term
  as \(A_0-r_1 A_0/(1-r_1)\) rounding the subtraction operand up.
  For the second term floor the residual product, then its quotient.

For the vertices use
  \(2(s+m)A_0+2(sy+mw)(B_0-A_0)+(1-s-m)W_0\),
  with exact signed differences, flooring only the combined value.
  For \(b,u\) round lower endpoints down and upper endpoints up.
  In (9) subtract the ceiling of the product. In the first brace of
  (10) use upper \(\gamma,\delta\) in the negative terms and lower
  \(\gamma\) in the positive term, flooring the signed sum.
  Floor the second brace and use lower \(\rho\). The program checks
  the resulting brace bounds are nonnegative before multiplying,
  and floors the combined contribution of both products.

\textbf{Finite result.} TREE ends exactly after \val{cells} terminal
cells of total area \(1/2\). Each policy covers 320 endpoint cases
per assigned cell. Policy 0 requires \(8(i+j+2)\le n\), so
Section~\ref{part:8} covers its medium cases. All other checks give
at least \(10001/10000\), with minimum
\(\frac{\val{least}}{10^{24}}>1 \).

\section{Sharpness and the offline pointwise inequality}

Drop \(x_i=0\) and enable each remaining item independently with
probability \(x_i\) (use the empty tree if none remain). For virtual
bits \(E_iX_i\) take means \(x_i p_i\), nominal loads \(a_i x_i p_i\)
and costs \(a_i E_iX_i\) throughout. Big items get probability \(c\)
on the chain, others at least \(c\) by Sections~\ref{part:6}
and~\ref{part:9}. Disabled calls cost zero and reservations only reduce
capacity, so real tests fit after contraction even on null paths.
Section~\ref{part:1} gives test probabilities at least \(cx_i\).

Offline, apply this with \(x_i=1\) to inclusion bits of means \(z_i\)
on indices with \(a_i z_i>0\). Tested successes form a feasible subset
(possibly empty), each included with probability at least \(cz_i\)
by Section~\ref{part:1}. Add all sampled zero-size items. Nonnegativity
gives expected value at least \(c\,v\cdot z\), and the optimum dominates
each selection.

Sergeev's \(x\) is our \(z\) in the fractional polytope for sizes
in \([0,1]\) \cite{Sergeev}. For positive values the denominator
vanishes only at the origin, where the extension gives one.
We assign one at every zero denominator for nonnegative values.

For both sharpness assertions use Sergeev's class-one family
\cite{Sergeev} with its small parameter equal to twice ours.
Take \(n\ge2,\ a=1/2+\varepsilon,\ 0<\varepsilon\le1/2\), common
mean \(p=1/(na)\), and all \(x_i=1\). The load is one and at most
one success can be tested. If all testing probabilities are at least
\(\theta\), the expected number of tested successes is at least
\(np\theta\) by Section~\ref{part:1} and at most the probability of any success.
Thus
\(\theta\le a\bigl(1-(1-1/(na))^n\bigr)\).
With unit values and \(z_i=p\) the offline optimum is the indicator
of any success, giving exactly this ratio. Let \(n\to\infty\) for
fixed \(a\) and then \(\varepsilon\downarrow0\). The upper bound
tends to \(c\), ruling out each strictly larger uniform factor.

\section{From capacity to a bound on the total number of splits}

Return to \(0<p_i<1\), integral \(S\ge1\), \(K_S=S+1\),
\(L=\log_2 K_S\), \(h_i=h(p_i)\) and gains \(g_i=w_i^2p_i(1-p_i)\).
The program maximizes \(g\cdot x\) subject to
\[
  x\in[0,1]^n,\qquad \sum_i x_i\le S,\qquad \sum_i x_i h_i\le L. \tag{12}
\]

\subsection{Information and gain}\label{part:10}
For a fixed \(S\)-split tree the
vector \(M_i=\Pr(i\text{ tested})\) satisfies (12) and its explained
variance for \(f=\sum_i w_i X_i\) equals \(g\cdot M\).

Indeed, a leaf fixes exactly its tested bits, so untested bits remain
independent with unchanged laws. Subtracting the mean remaining
variance from \(\sum g_i\) gives \(g\cdot M\), while \(0\le M_i\le1\)
and \(\sum M_i\) is expected depth, at most \(S\).
Leaf information is the sum of negative base-two log probabilities
of the path outcomes, with expectation \(\sum_i M_i h_i\) by
Section~\ref{part:1}. For \(J\le S+1\) positive leaf masses \(P_j\),
\(\ln t\le t-1\) gives
\(\sum_j P_j\ln(1/(J P_j))\le\sum_j(1/J-P_j)=0\),
bounding this expectation by \(\log_2 J\le L\).

\subsection{Unrestricted tree}\label{part:11}
Take \(S\) sufficiently large that
\(D=L-32\log_2 L>0\), and any \(x\) satisfying (12). Omit \(x_i=0\).
Call the less probable bit the minority (bit 1 in a tie). Put
\(q_i=\min(p_i,1-p_i)\), \(\lambda_i=\log_2(1/q_i)\) and
\(\beta_i=-\log_2(1-q_i)\).
Then \(0<\beta_i\le1\le\lambda_i\) and
\(h_i=q_i\lambda_i+(1-q_i)\beta_i\).
Independently enable \(i\) with probability \(e_i=x_iD/L\) by
a hidden bit \(E_i\). There is a virtual procedure examining \(i\)
with probability at least \(c\), charging at most one total capacity,
and terminating on any enabled minority observation with \(\lambda_i>D\).

Take success to mean an enabled minority. For the chain and blocks,
including the clocks in (3) and (4), use
\[
 p_i^{\rm virt}=e_i q_i,\qquad
 a_i=\min(1,\lambda_i/D),\qquad
 d_i=x_i h_i/L=e_i h_i/D .                                      \tag{13}
\]
By (12), \(\sum d_i\le1\), and \(a_i e_iq_i\le e_iq_i\lambda_i/D\le d_i\).
Charge size on success alone on the chain and in medium tests.
For tiny tests in blocks charge zero if disabled, otherwise the
outcome information divided by \(D\). This costs at most
\(a_i=\lambda_i/D\) with mean \(d_i\). Bit-cost pairs are independent
across items and scheduling uses laws without revealing enablements.
Sections~\ref{part:5},~\ref{part:6} and~\ref{part:9} now apply,
including padding when nominal load exceeds mean success cost.
If \(\lambda_i>D\), the item is big, tested only on the chain, and
success consumes one, leaving an empty block. By Section~\ref{part:1}
the real test probability given \(E_i=1\) is at least \(c\).

\subsection{Two exceptional events}\label{part:12}
Sample all chain times \(T_i\)
from (3) even for items never examined. Define the private variables
\[
 N=\sum_i E_i,\qquad
 M=\sum_i E_i\beta_i
       \left({\bf1}_{1/3<a_i\le1/2}+{\bf1}_{T_i\le1}\right).
\]
Let \(\mathcal B=\{N>S-K_S/L\}\cup\{M>16\log_2 L\}\).
For all sufficiently large \(S\), uniformly in the instance and
retained \(i\), \(\Pr(\mathcal B\mid E_i=1)\le2/L^2\).

These events depend only on private randomness. For \(0<q\le1/2\),
\(\ell_q=-\ln(1-q)\) satisfies \(\ell_q\log_2(1/q)\le h(q)\).
Indeed \(\ell_q-q\le q^2/(2(1-q))\) by the logarithm series, and
\(\ln(1/q)\le(1-q)/q\). Multiplying gives
\((\ell_q-q)\ln(1/q)\le q/2\le(1-q)\ell_q\), as required.

Medium items have \(\lambda_i>D/3\), and in every class
\(\Pr(T_i\le1)\le b_i\le2\lambda_i/D\) by (3).
Hence by independence and the logarithm bound,
\(\mathbb E M\le(5/D)\sum_i e_i\beta_i\lambda_i
\le(5/(D\ln2))\sum_i e_i h_i\le5/\ln2\).
Conditioning on one enablement preserves independence and adds at
most two to this bound since each summand lies in \([0,2]\).
On that interval \(2^t\le1+3t/2\) by convexity, so multiplying
expectations and using \(1+t\le e^t\) gives
\(\mathbb E[2^M\mid E_i=1]\le \exp\bigl((3/2)(5/\ln2+2)\bigr)\).
Divide by \(L^{16}\) to bound the conditional probability of the
second event by \(L^{-2}\) eventually.

Under the same conditioning \(N\) is a sum of independent bits (one constant) of total
mean \(\nu\le SD/L+1\le K_S\). Eventually \(32S\log_2 L\ge2K_S+L\),
so \(S-K_S/L-\nu\ge K_S/L\). Each bit of mean \(\theta\) contributes
\(e^{-t\theta}(1+\theta(e^t-1))\le\exp(\theta t^2)\) to the centered
exponential moment for \(0<t\le1\), since \(j!\ge2^{j-1}\) gives
\(e^t-1-t\le t^2\). Multiplying and taking \(t=1/(2L)\) bounds
the first event by \(\exp(K_S t^2-tK_S/L)=\exp(-K_S/(4L^2))\),
eventually at most \(L^{-2}\) since \(K_S=2^L\). The union bound
gives the assertion uniformly.

\subsection{Counting splits}\label{part:13}
Replace each seed in \(\mathcal B\)
by the empty tree. Every resulting deterministic tree has at most
\(S\) internal nodes for all sufficiently large \(S\).

Fix a good seed, including all block coins, and contract disabled
calls. The chain continues on majority outcomes for at most \(N\)
splits since each uses a distinct enabled item. Disjoint blocks
attach at minority branches or upon a clock ring or deadline,
possibly at the root.

Take a leaf in a block with at least one real split. Its whole path
excludes minorities with \(\lambda_i>D\) by Section~\ref{part:11}.
Minorities anywhere on the path and tiny majorities in blocks
are charged their information divided by \(D\), hence contribute at
most \(D\) bits together. Remaining majorities occur on the chain
at \(T_i\le1\) or in medium block tests, contributing at most \(M\)
even if counted twice there. Disabled calls reveal nothing. For
this seed independent of the bits, the whole leaf therefore has mass
at least
\(2^{-D-16\log_2 L}=L^{16}/K_S \).
All these leaf events are disjoint, even between blocks, so together
they number at most \(K_S/L^{16}\). A binary subtree has one fewer
internal node than leaves, so this also bounds all block splits.
Terminal branches from exceptionally rare minorities need no mass
bound since they add no block splits. Adding the chain gives at most
\(S-K_S/L+K_S/L^{16}\le S\), as claimed.

\textbf{Simultaneous lower bound.} Given \(E_i=1\), abort loses at
most \(2/L^2\) by Section~\ref{part:12}, without any independence
assumption between abort and testing. Multiplying by \(e_i\) gives
the first bound in Theorem~\ref{thm:3}. The second holds eventually
since \(16-32c=16e^{-2}>0\) and \(2/L^2=o(\log_2 L/L)\).
All thresholds are absolute. For zero targets the empty tree suffices.
Apply the guarantee to an optimizer of (12) and use Section~\ref{part:10}.
The best deterministic tree does at least as well as the average.
For positive optimum, division and the infimum give
\(c_S\ge c-16\log_2 L/L\).

\textbf{Reverse bound.} For large integer \(S\) set \(p_i=q=K_S^{-1/2}/L\),
\(n=\lfloor L/h(q)\rfloor\) and \(w_i=1/\sqrt{q(1-q)}\).
Integrating \(1/(1-t)\) gives \(q\le-\ln(1-q)\le q/(1-q)\), hence
\(h(q)/q=L/2+\log_2 L+O(1)\) and
\(nq=L/(h(q)/q)+O(q)=2+O(\log_2 L/L)\).
Eventually \(1\le n\le S\), so all ones are feasible and unit gains give optimum \(n\).
By Section~\ref{part:10} explained variance equals expected depth, the sum of
internal node masses. At most \(n\) such nodes lie on the majority chain,
with masses \((1-q)^j\) from \(j=0\). Elsewhere a minority bounds each mass by \(q\).
Thus \(c_S\le (1-(1-q)^n)/(nq)+Sq/n\), with \(Sq/n=S q^2/(nq)=O(L^{-2})\).
The log series gives \(|n\ln(1-q)+nq|\le nq^2/(2(1-q))=O(q)\).
Hence the first term is \(k(nq)+O(q)=c+O(\log_2 L/L)\)
since \(|k'(t)|\le\int_0^1 v\,dv=1/2\) for \(t\ge0\).
With \(L=\log_2(S+1)\) the two bounds prove Theorem~\ref{thm:rate}.

\textbf{Proof comparison.} We construct random tests directly. Lean uses
duality on trees obtained for each nonnegative price vector.
Its one- and two-success bounds optimize block value, discarding medium
items with gain per unit success probability below the continuation price
before ordering. For continuation at least \(\alpha-\beta N\) after \(N\)
successes in the two-success case, the price is \(\beta\).
The penalty \(\beta\lambda\mu(\lambda)\) in the value bound does not
imply \(\mathbb E N\le\lambda\mu(\lambda)\) for that order.
For unequal loads Lean takes an infimum over finitely supported
nonnegative consumption laws with bounded mean.
Its cover uses different cells and policies for the same testing
guarantee. To repeat the integer check
above with the standard library alone, run \texttt{python3 -I compute.py}
in the \texttt{paper/} folder of this paper's public repository.

In \texttt{fidelity.json} nine claims carry the \texttt{is\_main} flag.
C1 and C9 cite the same declaration for Theorem~\ref{thm:joint},
so these claims give eight distinct main results.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Adaptive\penalty1000{}Decision\penalty1000{}Trees\penalty1000{}Prove\penalty1000{}Sergeev\penalty1000{}Sharp\penalty1000{}Knapsack} ($430$ declarations axiom-checked in the sealed snapshot, plus $86$ generated lemmas; $427$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 11/11 exact (automated check only). Witnesses (AdaptiveDecisionTreesProveSergeevSharpKnapsack/axioms.out): 7 of 7 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($31$ definitions, $11$ theorem signatures), $7$ of $7$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/sergeev-knapsack-correlation-gap-conjecture}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:1}: Knapsack testing & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}knapsack\_\allowbreak{}testing} \\
Theorem~\ref{thm:testsharp}: Sharpness for tests & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}knapsack\_\allowbreak{}testing\_\allowbreak{}sharp} \\
Theorem~\ref{thm:2}: Offline knapsack & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}offline\_\allowbreak{}knapsack} \\
Theorem~\ref{thm:offsharp}: Sharpness offline & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}offline\_\allowbreak{}knapsack\_\allowbreak{}sharp} \\
Corollary~\ref{cor:sergeev}: Sergeev's conjecture & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}sergeev\_\allowbreak{}conjecture} \\
Theorem~\ref{thm:3}: Split budget & Lean Kernel & \texttt{Adaptive\penalty5000{}Testing.\allowbreak{}split\_\allowbreak{}testing} \\
Theorem~\ref{thm:rate}: Rate & Lean Kernel & \texttt{Adaptive\penalty5000{}Testing.\allowbreak{}split\penalty5000{}Ratio\_\allowbreak{}rate} \\
Theorem~\ref{thm:joint}: Joint guarantee & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}sharp\_\allowbreak{}testing\_\allowbreak{}offline\_\allowbreak{}and\_\allowbreak{}split\_\allowbreak{}rate} \\
Proposition~\ref{prop:prob}: Testing probability & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}test\penalty1000{}Prob\_\allowbreak{}eq\_\allowbreak{}probability} \\
Proposition~\ref{prop:variance}: Prediction error & Lean Kernel & \texttt{Adaptive\penalty1000{}Testing.\allowbreak{}explained\penalty1000{}Variance\_\allowbreak{}eq\_\allowbreak{}variance} \\
Proposition~\ref{prop:max}: Attainment & Lean Kernel & \texttt{Adaptive\penalty5000{}Testing.\allowbreak{}maxima\_\allowbreak{}attained} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}